\documentclass[EJP,preprint,NODS,nobera]{ejpecp}
\usepackage{booktabs,xcolor}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!50!black}
\makeatletter
\let\@EJPLOGO\@empty
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}

\newcommand{\PP}{\mathbb P}

\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\allowdisplaybreaks[2]
\TITLE{Third-order amplification of nonnegative vectors under correlation constraints}
\SHORTTITLE{Third-order amplification under correlation constraints}
\AUTHORS{Sen Zhang\thanks{Department of Public Basic Courses, Nanjing University of Industry Technology, China.\newline
\href{mailto:szhang@niit.edu.cn}{\texttt{szhang@niit.edu.cn}}.
\href{https://orcid.org/0009-0009-4331-3465}{ORCID 0009-0009-4331-3465}.}}
\DEDICATORY{Preprint}
\AMSSUBJ{60E15}
\AMSSUBJSECONDARY{60G50, 60F05}
\ABSTRACT{Consider the largest ratio of the second moment of a sum of nonnegative coordinates to the sum of their second moments. Across each gap we bound the uncentered correlation of all one-sided functions vanishing at the zero vector. For bounds $a(\log k)^{-\beta}$ with $0<\beta<1/3$, we determine the first three terms in the logarithm of this ratio. The coefficient of $a^3\int_1^{\log N}x^{-3\beta}\,dx$ is $(6\log^2 2-\pi^2/24)/\pi^3$. For a constant bound $\kappa$ we obtain the same cubic coefficient in the small-$\kappa$ expansion of the limiting growth exponent. The upper bounds use a comparison at two radii and two successive independent thinnings. Binary renewal clusters give the lower bounds.}
\begin{document}
\hypersetup{pdfauthor={Sen Zhang},pdftitle={Third-order amplification of nonnegative vectors under correlation constraints},pdfsubject={Probability theory, preprint}}

\section{The finite problem and its growth exponent}\label{intro}

How much can positive cross terms increase the second moment of a sum if every two disjoint intervals admit only weakly correlated observations? For rare events the natural constraint is uncentered. Indeed, on a probability space, if each reading is supported on an event of probability at most $v$, then $|\E F|\le\sqrt v\|F\|_2$ and likewise for $G$. A maximal correlation bound $\rho$ therefore gives $|\E FG|\le(\rho+v)\|F\|_2\|G\|_2$.

Let $Y_1,\ldots,Y_N$ be nonnegative on a finite measure space, with $0<D_2=\E\sum_iY_i^2<\infty$. We use $\E$ for integration and $\PP$ for the measure. At every admissible cut $1\le i<i+k\le N$ require
\[
 |\E F(Y_1,\dots,Y_i)G(Y_{i+k},\dots,Y_N)|
 \le \rho_0(k)\|F\|_2\|G\|_2 .
\]

The tests are square-integrable real Borel functions vanishing at the zero vector on their own side. We write
\[
 \Gamma(N)=\sup\frac{\E(\sum_iY_i)^2}{D_2}.
\]
Rescaling the measure does not change this problem. Restriction to an interval, zero padding and coordinatewise maps preserving zero are allowed. We can also fix independent labels, apply the cut inequality and average. We write $L=\log N$ and use natural logarithms.

Define $\mathcal B(z)=z\,\mathrm B((1+z)/2,(1+z)/2)$, with $\mathrm B$ the beta function, and let $g$ denote its inverse near zero. Set
\[
 c_3=(6\log^2 2-\pi^2/24)/\pi^3,\qquad
 I_s(x)=\int_1^{\max(1,x)}v^{-s}\,dv .
\]
\begin{theorem}[Logarithmic constraints]\label{power}
Fix $a>0$ and $0<\beta<1/3$. For $\rho_0(k)=a(\log k)^{-\beta}$ at $k\ge2$, with no condition at distance one,
\[
 \log\Gamma(N)=\frac a\pi I_\beta(L)+\frac{2a^2\log2}{\pi^2} I_{2\beta}(L)
       +c_3a^3 I_{3\beta}(L)+O_{a,\beta}\left(\frac{L^{1-3\beta}}{\sqrt{\log L}}\right).
\]
The same formula holds with $\rho_0(k)=a[\log(e+k)]^{-\beta}$ for all $k\ge1$. In both cases it holds even for the supremum over binary vectors.
\end{theorem}

\begin{theorem}[Constant constraints]\label{constant}
Fix $\kappa>0$ and suppose $\rho_0(k)=\kappa$ for all $k\ge1$. The limit
\[
 \lambda(\kappa)=\lim_{N\to\infty}\frac{\log\Gamma_\kappa(N)}{\log N}
\]
exists and satisfies, as $\kappa\downarrow0$,
\[
 0\le\lambda(\kappa)-g(\kappa)=O\left(\kappa^3/\sqrt{\log(1/\kappa)}\right),\qquad
 g(\kappa)=\kappa/\pi+2\log2\,(\kappa/\pi)^2+c_3\kappa^3+O(\kappa^4).
\]
\end{theorem}

Okechukwu \cite[Section 5.1]{constants} formulated a finite optimization problem with a dyadic alphabet in connection with the central limit theorem under maximal correlation mixing. The analysis in \cite[Sections 5 and 7]{constants} gives a coefficient $2/\pi$ when the multiplier times the integrated rate tends to zero, as well as a lower bound for each fixed multiplier. The order of limits matters here. For fixed $a$ the integrated bound diverges and the leading coefficient in Theorem~\ref{power} is $1/\pi$. Theorem~\ref{power} applies to that alphabet by inclusion, since it contains zero and one. A second-order estimate in the range $1/3<\beta<1/2$ was proved in \cite[Theorem 3.1]{zhang}. We adapt the exponential fields and the radius comparison of \cite[Sections 6--11]{zhang}. Here the cubic term diverges and a logarithmic loss multiplying that term would obscure its coefficient. The results concern finite amplification. They do not assert an endpoint CLT or exact optimality of renewal laws at a fixed length.

\lead{Outline}
A physical gap will be assigned a length on an auxiliary line. As these lengths decrease, an energy of one-sided exponential sums increases. The inverse $g$ enters when we match the cut test on a gap to the speed of this decrease. A global comparison of radii costs a power of a logarithm. For the fastest decreases we replace it by a local estimate at two neighboring radii in Section~\ref{local}. Finally, waiting for every gap to disappear would cost too much time. In Sections~\ref{switch} and~\ref{rounds} we change the point set twice. Each change requires a bound for a slightly higher moment obtained before that change. Section~\ref{lower} supplies the binary examples.

\subsection{Two time scales}
In the power case use the weaker constraint of Theorem~\ref{power} and put
\[
 b=\beta/(1-\beta),\qquad
 \tau(x)=\int_{x_*}^{\max(x,x_*)}g(ay^{-\beta})\,dy
\]
for fixed sufficiently large $x_*$. In the constant case fix $0<b<1/2$ and put $\tau(x)=g(\kappa)x$. Write $T=\tau(L)$, $x(t)=\tau^{-1}(t)$ for $t>0$, and $\alpha_t=\tau'(x(t))$. We take $T$ large, subject in the constant case to $g(\kappa)\le C_0T^{-b}$ for fixed $C_0$. Set
\[
 \ell=\log T,\qquad U=T^{1-2b},\qquad \epsilon=\ell^{-30}.
\]

For binary coordinates put $K=\sum_iY_i$, $D_1=\E K$ and $A_p(N)=\sup_{D_1>0}\E K^p/D_1$ over admissible binary laws.

\begin{proposition}\label{mainup}
Uniformly under these conditions,
\[
 \begin{aligned}
 \log A_p(N)&\le(p-1)T+O(U/\sqrt\ell)
           &&(2\le p\le2+\epsilon/2),\\
 \log\Gamma(N)&\le T+O(U/\sqrt\ell).
 \end{aligned}\tag{R1}\label{eq:R1}
\]

\end{proposition}
For the logarithmic constraint, $x(t)\asymp t^{1+b}$, $\alpha_t\asymp t^{-b}$ and $|(\log\alpha_t)'|\le C/t$ for large $t$, by differentiation. For the constant constraint we only have $x(t)\gtrsim t^{1+b}$ and $\alpha_t\lesssim t^{-b}$ on $1\ll t\le2T$. Its logarithmic derivative is zero. All constants below are uniform in this latter regime.

\section{Two preliminary count bounds}\label{coarse}

First, at every length,
\[
 \mathbb EK^4\le C e^{C T}\PP(K>0). \tag{R2}\label{eq:R2}
\]

Call the distances between successive ones $D_i$. Let $c(D)=\exp\{m_1(\tau(\log D)-T)\}$, $c_i=c(D_i)$ and $c_0=c_K=1$. Take $m_1$ large. Restrict first to a residue class modulo a large fixed power of two, keeping the original indices. Let $F_i,G_i$ be nonnegative readings of the history through point $i$ from the left and right respectively.

At each dyadic scale $d$ from this modulus onwards, use cuts of gap $d/8$. Read $F_i$ at the nearest point on the left, multiplied by $\sqrt{c(j+1)-c(j)}$ for distance $d/4\le j<2d$ from the left end of the cut. Use the reflected test on the right, and zero if missing. For $D_i\in[d,2d)$, keep $d/4\le j\le d/2$. Then $j'=D_i-d/8-j$ is also in range. On both unit cells $c\ge c_i/2$ and $\tau'\ge\tau'(\log D_i)$ if the modulus is sufficiently large and, in the constant case, $\kappa$ sufficiently small. Thus the product of weights is at least $c' m_1 c_i\tau'(\log D_i)/D_i$ for an absolute $c'>0$. Divide by the cut coefficient, at most $C\tau'(\log D_i)$, and sum. Each $j$ occurs at most four times. A point stays visible only up to the next point, so its squared weights telescope. Cauchy--Schwarz gives
\[
 \E\sum_{i<K}c_iF_iG_{i+1}
 \le \frac{C}{m_1}
  \left(\E\sum_{i\le K}c_i F_i^2\,
        \E\sum_{i\le K}c_{i-1}G_i^2\right)^{1/2}.
\]

Let $J=\1_{\{K>0\}}+\sum_{i<K}c_i$. Lay the successive lengths $c_i$ on $[0,J-1]$ for a nonempty pattern. Use $F_i=(1+\sum_{1\le j<i}c_j)^{3/2}$ and $G_i=(1+\sum_{i\le j<K}c_j)^{3/2}$. On interval $i$ these give $F_i\ge t^{3/2}$ and $G_{i+1}\ge(J-1-t)^{3/2}$ since $c_i\le1$. The left side dominates $\mathrm B(5/2,5/2)\E(J-1)_+^4$. Each square sum is bounded by $\E J^4$. Absorb on $J\ge2$ by choosing $m_1$ large. Then $\E J^4\le C\PP(K>0)$. Use $K\le e^{m_1 T}J$ and convexity over the finitely many classes.

\lead{Higher moments at constant cuts}
For a binary vector of length $n$ with all cut bounds $\kappa_c$, denote its count by $M_c'$. Suppose $p_0\ge2$ and $\xi=C_3 4^{p_0}\kappa_c$ is small. Use $c(D)=(D/n)^\xi$, $c(0)=0$, and adjacent cuts with all $j\ge0$. For $j+j'=D-1$, Cauchy--Schwarz on each cell shows that the sum of products is at least
\[
 \int_0^D \sqrt{c'(t)c'(D-t)}dt=\mathcal B(\xi)c(D).
\]

The coefficient in the preceding comparison becomes $\kappa_c/\mathcal B(\xi)\le C/(C_3 4^{p_0})$. With exponent $(p_0-1)/2$ in the readings the middle half of the beta integral gives at least $\frac12(3/16)^{(p_0-1)/2}$. Taking $C_3$ large gives $\E(J-1)_+^{p_0}\le\E J^{p_0}/2$. Use $(J-1)_+^{p_0}\ge J^{p_0}-p_0J^{p_0-1}$, H\"older on $J>0$ and $M_c'\le n^\xi J$ to obtain
\[
 \E(M_c')^{p_0}
 \le (2p_0)^{p_0} n^{\xi p_0}\PP(M_c'>0).
 \tag{R3}\label{eq:R3}
\]

\section{A cut inequality on an auxiliary line}\label{axis}

\subsection{Lengths, masses and energy}
We work throughout with
\[
 \begin{gathered}
  2\le p\le2+2\epsilon,\quad q=p/2,\quad\delta=q-1,\quad
  B=T^b/\ell^{1/4},\quad H=\ell^{200},\quad H_*=\ell^6,\\
  T/2\le t_l\le2T,\qquad R_0=T^{1000},\qquad r_0=\log R_0 .
 \end{gathered}\tag{R4}\label{eq:R4}
\]

Here $l$ indexes one or two families of points. A single family can consist of the original points or those left after one or two independent thinnings. In a pair of families the new points are an independent thinning of the old ones, which may themselves have been sampled. Labels are independent across sites. Only the most recently selected points carry mass, each with mass $1/\pi_s$ for cumulative selection probability $\pi_s$. During any one evolution the labels stay fixed.

Lay out the old gaps in order. Insert each new gap immediately after its left endpoint, ahead of the old gaps that it spans. Keep old gaps beyond the extreme new points. This gives disjoint segments of a line. For family $l$ and physical distance $D$, the unscaled length is $a_l C(v)$ with $0<a_l\le1$, age $v=t_l-\tau(\log D)$ and $C(v)=\exp(-Y(v))$, $Y(v)=\int_{-\infty}^v h(w)\,dw$, where
\[
 h(v)=
 \begin{cases}
 0&v\le0,\\
 v^4/(v^4+(1-v)^4)&0<v<1,\\
 1&1\le v\le H,\\
 \min\{B,1+y^4/(1-y)^2\},\quad y=v-H&H<v<H+1,\\
 B&v\ge H+1 .
 \end{cases} \tag{R5}\label{eq:R5}
\]

Put $f=hC$. We distinguish $C(v)$ from generic constants by its argument. Divide positions by $R=e^r$ and write $z_i,m_i$ for the resulting mass locations and masses. Define
\[
 P_j(x)=\sum_{z_i\le x}m_i e^{-j(x-z_i)},\qquad
 Q_j(x)=\sum_{z_i\ge x}m_i e^{-j(z_i-x)}.
\]

At a source include its mass in the specified one-sided reading. Elsewhere write $P=P_1$, $Q=Q_1$, $S=\sum_i m_i e^{-|x-z_i|}$, $D_-=P-Q$. Brackets denote $\E\int_\R dx$, with subscript $l$ for the corresponding segments. The time variable $s$ will specify the $a_l,t_l$. Put
\[
 M=\tfrac12\langle P^p+Q^p\rangle,\quad
 Z=\langle S^{p-2}D_-^2\rangle,\quad \Lambda=Z/M,\quad
 \mathcal F(s,r)=\log M-(p-1)r .
 \tag{R6}\label{eq:R6}
\]

Empty configurations contribute zero. Integration between successive sources gives
\[
 p\int P^p=\sum_i[(P(z_i-)+m_i)^p-P(z_i-)^p].
 \tag{R7}\label{eq:R7}
\]

The reflected formula holds as well. The jump on the right increases with the incoming field. Thus shortening a gap can only increase the energy, and $M\ge\pi_s^{1-p}D_1/p$. Increasing $R$ by $A\ge1$ replaces $P$ in the original coordinates by $P_{1/A}$, the convolution with $\delta_0+(1-A^{-1})e^{-y/A}\1_{\{y>0\}}dy$ of mass $A$. Changing variables costs $1/A$, so
\[
  M(r)\le M(r+\log A)\le A^{p-1}M(r).
  \tag{R8}\label{eq:R8}
\]

In particular $\mathcal F$ is uniformly Lipschitz in $r$.

Assume $\zeta=\max_l a_l/R\le T^{-200}$. A segment is short if $\log D<x(t_l)/2$. Since $t_l-\tau(x(t_l)/2)\ge ct_l$, the short segments have total scaled length at most $2K\zeta e^{-cBT}$. If $Z_m$ is the total mass, convexity gives $\E[Z_m^p\mid Y_1,\ldots,Y_N]\le\pi_s^{1-p}K^p$. By $K^{p+1}\le K^4$ and \eqref{eq:R2} the integral of $P_j^p+Q_j^p$ on short segments divided by $M$ is $O(T^{-80})$ even after multiplication by $B^3$. This estimate is uniform in the sampling probability.

\subsection{Testing above an age threshold}
Fix a family. Write $t=t_l$, $\alpha=\alpha_t$, $m=2\log 2$, $a'=m\alpha$ and $k=C(v-a')/C(v)$, with $k$ now a norm coefficient. For a segment $e$ let $U_e,V_e$ be nonnegative functions of the history through the left endpoint and the future from the right endpoint, respectively. They must be defined at every vertex, including the terminal left reading and the initial right reading, without knowing if the opposite history is empty. Let $b_e=a_l C(v)/R$. There is a coefficient $\gamma\ge0$ independent of the radius and of the threshold $u$ such that
\[
 \begin{aligned}
 \E\sum_{e:v\ge u} b_e\gamma U_eV_e
 &\le\frac12\E\sum_e b_e
 \frac{C(\max(v,u)-a')}{C(v)}(U_e^2+V_e^2)\\
 &\quad+\frac{a_l C(u-a')}{2R}
            \E(U_{\rm end}^2+V_{\rm start}^2).
 \end{aligned}\tag{R9}\label{eq:R9}
\]

The unrestricted inequality uses $u=-\infty$.

To prove this, read the appropriate history at the nearest point of this family on each side of a physical cut. At distance $j$ from the corresponding end of the cut multiply by $w_j$, where before imposing the threshold
\[
 w_j^2=\int_{[j,j+1]\cap(e^{x_*},\infty)}
 f(t-\tau(\log y)-a')\,\tau'(\log y)\frac{dy}{y}.
\]

Use lower endpoint $1$ in the constant case. For a threshold insert $\1_{\{t-\tau(\log y)\ge u\}}$ inside the integral. For logarithmic cuts multiply the reading also by $\omega_i(j)=\phi((\log j)^{2/3}-i)$, $i\ge0$ integral, with $\omega_i(0)=0$ and $\phi(s)=\cos(\pi s/2)\1_{\{|s|\le1\}}$. Use cut separation $k_i=\max(2,\lfloor\exp((i-3)_+^{3/2})\rfloor)$. For the constant constraint use a single window equal to one and separation one.

Divide each cut inequality by $\rho_0(k_i)$, bound the product of norms by the mean square and sum. Since $\sum_i\omega_i(j)^2=1$ for $j\ge1$, the square weights from one point towards the next sum to at most $C(\max(v,u)-a')$, or $C(u-a')$ at the outer end. On the product side keep consecutive points. If $v\ge u$, both cells for $j+j'=D-k_i$ end by $D$, so the truncation is immaterial. It is therefore enough to choose $\gamma$ with
\[
 C(v)\gamma\le\sum_i\rho_0(k_i)^{-1}
      \sum_{j+j'=D-k_i}\omega_i(j)\omega_i(j')w_jw_{j'},
 \tag{R10}\label{eq:R10}
\]
using untruncated weights, and multiply by $a_l/R$.

\subsection{The cancellation in the test}
Set $\gamma=0$ on short segments and for $v<3\alpha$. Call all other segments active. Everywhere $0\le k-1\le C\alpha h$ by monotonicity and $\alpha B=o(1)$. On active segments we can choose $ch\le\gamma\le h+k-1$ so that
\[
\begin{aligned}
 0\le h+k-1-\gamma
 &\le E(t)+C\ell^{40}t^{-2b}|h-1|^{1/2}
                         &&(h\le H_*),\\
 \gamma&=(1-C_1\alpha h)h &&(h>H_*),\\
 E(t)&=C\ell^{450}(t^{-2(1+b)/3}+t^{-1-b}+t^{-3b}).
\end{aligned}\tag{R11}\label{eq:R11}
\]

On nonshort segments with $v<3\alpha$, $h=O(\alpha^4)$ is covered by $E(t)$. Fix $C_1$ sufficiently large and then take $T$ large enough that $C_1\alpha B<1/2$.

\lead{The grid}
Put $X=\log D$, $\alpha_D=\tau'(X)$ and $\chi_D=\mathcal B(\alpha_D)/\pi$. On active segments $x(t)/2\le X\le x(t)$ and $\alpha\le\alpha_D\le C\alpha$. For the power constraint keep $z=j/D\in[T^{-100},1-T^{-100}]$. A nonzero $\omega_i(j)$ implies $\log k_i=X+O(X^{1/3}+\ell)$ and $k_i/D\le e^{-cX^{1/3}}$. Thus $\rho_0(k_i)\le\pi\chi_D(1+CX^{-2/3})$. With $j'=D-j$ the window inner product equals one minus half the squared distance of two unit vectors Lipschitz in their arguments. Restoring $j'=D-j-k_i$ changes at most two contributing terms, so the loss is bounded by
\[
 CX^{-2/3}\log^2(z/(1-z))+O(T^{-90}).
\]

The derivatives $\tau'$ on both cells are at least $\alpha_D$. The geometric factor is at least $(1-O(T^{-90}))/(D\sqrt{z(1-z)})$. Taking the infimum of $f$ on each cell reduces the lower bound for the right side of \eqref{eq:R10} divided by $C(v)$ to the following expression with the preceding losses,
\[
 \frac{\alpha_D}{\chi_D}\,
 \mathbb E_z\frac{\sqrt{f(v+u_1)f(v+u_2)}}{C(v)},\qquad
 d\mathbb P_z=\frac{dz}{\pi\sqrt{z(1-z)}} ,
 \tag{R12}\label{eq:R12}
\]
where $u_i=\tau(X)-\tau(\log y_i)-m\alpha$ for $y_i$ in the respective cells. Write $L_1=-\log z$ and $L_2=-\log(1-z)$. We first take cellwise lower bounds and only integrate fixed polynomials in $L_i$. Their interior quadrature error is $O(T^C/D)$ by differentiation and the omitted end moments are $O(T^{-45})$. In the constant case apply Cauchy--Schwarz directly to the densities at $y,D-y$ in paired unit cells. This gives the exact integral lower bound \eqref{eq:R12} over $[1/D,1-1/D]$, with $u_i=\alpha(L_i-m)$.

\lead{Rates up to $H_*$}
For $v\le H+1$ we have $\alpha_D=\alpha(1+O(H/t))$ and $u_i=\alpha(L_i-m)+O(\alpha\ell^2(H+1)/t+T^{-80})$ on the interior grid. Use the same interior range in the constant case. Replacing $\alpha_D/\chi_D$ by $\alpha/\chi$, $\chi=\mathcal B(\alpha)/\pi$, costs $O(\alpha H/t)$. The value and first two derivatives at zero of $\sqrt{f(v+u)/C(v)}$ are
\[
 a_0=\sqrt h,\qquad a_1=(\sqrt h)'-h\sqrt h/2,\qquad
 a_2=a_1'-ha_1/2 .
\]

Since $\E_z L_i=m$, the first-order displacements average to zero. Subtract $h+k-1$ from \eqref{eq:R12}. Use $\alpha/\chi=1+m\alpha+d_2\alpha^2+O(\alpha^3)$ and $k=1+m\alpha h+(m\alpha)^2(h^2-h')/2+O(\ell^{40}\alpha^3)$. The linear terms cancel and the quadratic coefficient is
\[
 d_2 h+\operatorname{Var}(L_1)a_0a_2+
  \operatorname{Cov}(L_1,L_2)a_1^2-\tfrac12m^2(h^2-h').
\]

It vanishes at $(h,h',h'')=(1,0,0)$, by the exact exponential identity
$(\alpha/\chi)\E_z e^{-\alpha(L_1+L_2-2m)/2}=e^{m\alpha}$. We use the identity only for the Taylor coefficients.

For $1/2\le h\le2$, $|h'|+|h''|\le C|h-1|^{1/2}$. Below $1/2$ the first three right derivatives of $\sqrt h$ are bounded near zero and $v-m\alpha>0$. For $2<h\le H_*$ the displaced rates stay below $2H_*$ and $|h^{(j)}|\le C h^{1+j/2}$ for $j\le3$. The normalized square root has derivatives bounded by $C(1+H_*)^{j+1/2}$. Products through total order three cost at most $C\ell^{40}$ and both joins are twice continuously differentiable. These bounds give \eqref{eq:R11}, including grid and clock errors in $E(t)$. Take the smaller of the available coefficient and $h+k-1$. For the lower bound $ch$ retain the middle third separately. There $v-m\alpha\ge(1-m/3)v$ and $C(v+u_i)/C(v)\ge c$, so no absolute error is divided by a possibly small $h$.

\lead{Higher rates}
On either side of the cap, $|h'|\le C h^{3/2}$ almost everywhere. Since $\alpha\ell\sqrt B=o(1)$, a displacement in the power case encounters rates at most $2h(v)$ and a negative displacement decreases the rate by a relative $O(\alpha\sqrt h)$. Using $e^{-u}\ge1-u$ gives the cellwise estimate
\[
 \frac{\sqrt{f(v+u_1)f(v+u_2)}}{C(v)}
 \ge h(v)\left[1-C\alpha h(v)(1+L_1+L_2)-O(B T^{-80})\right].
\]

Take the positive part when necessary. The window loss need only be multiplied by $h(v)$. Integrate using $\E_z(L_1+L_2)=4\log2$, $\alpha_D/\chi_D\ge1$ and $X^{-2/3}+T^{-45}=o(\alpha)$ in the power case. For constant cuts use $z,1-z\ge e^{-1/\sqrt\alpha}$. This lies in the exact integration range since $X\ge t/(2\alpha)$. Now $\sqrt{\alpha B}=o(1)$, the grid error is zero and the omitted mass is $O(e^{-1/(2\sqrt\alpha)})=o(\alpha)$. This proves the high-rate assertion of \eqref{eq:R11} uniformly.

\section{One-sided readings and the cut deficit}\label{tests}

\subsection{Reconstruction}
After locating the nearest point of the specified family, discard everything between that point and the physical cut. Rebuild the line on the observed side using only gaps with both endpoints seen. Use the same labels and parameters. Observe at the resulting endpoint, including its mass if present, and denote the fields by $\check P_j,\check Q_j$. Read zero in the absence of a point. The reading is constant as the observation moves inside the corresponding segment.

Consider the missing distances from an actual interior position. On the left of an old segment we miss part of that segment and at most one crossing new segment, inserted after the nearest new point to the left. This costs at most $2\zeta$. On its right the crossing segment is already on the left, so the loss is at most $\zeta$. On the left of a new segment only the traversed part is missing. On its right we miss the rest of the new segment and all old segments between its endpoints. The loss can be as large as the full scaled distance $d$ between those two masses. Call that new segment exceptional if $d>\sqrt\zeta$. The readings never test this event.

In each case all omitted lengths lie between the observation and the nearest mass on the relevant side. All its masses remain. Thus at ordinary positions all source distances on each side decrease by a common $O(\sqrt\zeta)$ and the relative errors for $1/2\le j\le7$ are $O(\sqrt\zeta)$. For an exceptional segment consider the full intervening distance of the pair. If $P_*$ is the maximum of the one-sided field from the left across this open interval, then
\[
 \int_{\rm pair}P_j^p\,dx=P_*^p(1-e^{-jp d})/(jp)
     \ge cP_*^p\min(1,d).
\]

The reconstruction is also bounded by this maximum, and similarly from the right. The exceptional segments have length at most $\zeta$ and their full intervals have disjoint interiors. By \eqref{eq:R8} the total integral of the true and reconstructed $p$th powers there is at most $C\sqrt\zeta M$. Beyond an outer endpoint the exponential tail controls its endpoint term, giving $C\zeta M$ after multiplication by $a_l/R$. Hence for tests involving $q$th powers of these fields and Euclidean lengths of fixed lists of them, replacement by true fields in \eqref{eq:R9} costs $O(B\sqrt\zeta M)$. Bounded marks can be retained throughout this replacement.

\subsection{Projections and angles}
Use the measures and deficits
\[
 \begin{gathered}
 dN=(P^p+Q^p)d\PP\,dx/(2M),\quad
 d\mu=(PQ)^q d\PP\,dx/M,\quad d\Gamma=\gamma\,d\mu,\\
 \Delta_l=\int_l k\,dN-\int_l d\Gamma+T^{-40},\qquad
 \Delta=\sum_l\Delta_l+\int_{\rm ext}dN .
 \end{gathered}
\]

Here $d\Gamma$ denotes a measure, distinct from the supremum $\Gamma(N)$. On the exterior of the laid segments take $h=\gamma=0$, $k=1$. Then $\int dN=1$, $d\mu\le dN$ and $\int(dN-d\mu)\le C\Lambda$ by $(P^q-Q^q)^2\le C S^{p-2}(P-Q)^2$. Testing with the reconstructed fields in \eqref{eq:R9} gives $\Delta_l\ge0$ and $\Delta\le3$, since replacement costs $O(T^{-70}M)$. For any left-readable $0\le V\le1$ constant on the corresponding segments,
\[
 \begin{aligned}
 \int Vd\Gamma&\le C\Delta+C\langle P^p V\rangle/M,\\
 \langle P^p V\rangle/M&\le C\Delta+2\int Vd\Gamma .
 \end{aligned}\tag{R13}\label{eq:R13}
\]

Indeed use $(1\pm V)\check P^q,\check Q^q$ in \eqref{eq:R9}, with $2V+V^2\le3V$ and $2V-V^2\ge V$. The exterior costs at most $2\int_{\rm ext}dN$ in the second bound. We also have the right-hand version, by testing that side directly.

Suppose $R\ge7(\max_l a_l)T^{200}$. For $j=1/2,2,\ldots,7$ use the Euclidean lengths of $(\check P^q,\check P_j^q)$ and its right counterpart in \eqref{eq:R9} and subtract the true scalar product. With $u=(P_j/P)^q$, $v=(Q_j/Q)^q$ on $PQ>0$, rationalization yields
\[
 \int\frac{(u-v)^2}{\sqrt{(1+u^2)(1+v^2)}+1+uv}\,d\Gamma
 \le\Delta(r)+\frac{M(r-\log j)}{jM(r)}\Delta(r-\log j)+O(T^{-40}).
 \tag{R14}\label{eq:R14}
\]

The coordinate change to $jx$ gives the factor $1/j$. The coefficients $k,\gamma$ are independent of $r$, and the ratio of energies is bounded by \eqref{eq:R8}. For $j\ge1$ the denominator is at most four. Also $|x^q-y^q|\ge |x-y|^q\ge |x-y|/2$ for $x,y\in[0,1]$ with $|x-y|\ge T^{-20}$. Thus, with zero ratios for zero denominators,
\[
 e=\max_{1\le j\le7}|P_j/P-Q_j/Q|,\qquad
 \int e^2 d\Gamma\le C D_7,\qquad
 D_7=T^{-40}+\sum_{j=1}^7\Delta(r-\log j).
 \tag{R15}\label{eq:R15}
\]

For $j=1/2$ the denominator in \eqref{eq:R14} is at most $4uv$, giving control of relative discrepancies.

\subsection{The upper tail of the rate}
For each fixed $d_0>0$,
\[
 \int_{\{h\ge d_0H_*\}}(dN+d\Gamma)\le C_{d_0}(\Lambda+T^{-35}).
 \tag{R16}\label{eq:R16}
\]

Indeed as the rate increases from $u/2$ to $u=d_0H_*$, $Y$ increases by at least $c\sqrt u$, since $h'\le C h^{3/2}$. Divide the increase of $Y$ into $\lceil\ell\rceil$ equal parts with successive rates $u_i$. In \eqref{eq:R9} use the first age attaining $u_i$. Below $u_{i-1}$ the norm coefficient is at most $Ce^{-c_{d_0}\ell^2}$, as the shift costs at most $e^{m\alpha B}\le2$. Elsewhere, except on short segments, $\gamma\ge c_{d_0}H_*$. Replace $dN$ by $d\mu$ at cost $C\Lambda$. Writing $G_i=\int_{h\ge u_i}d\Gamma$, we obtain
\[
 G_i\le C_{d_0}G_{i-1}/H_*+C(\Lambda+T^{-40}+e^{-c_{d_0}\ell^2}).
\]

Start at $G_0\le2$ and use $(C_{d_0}/H_*)^{\lceil\ell\rceil}=o(T^{-40})$. Restoring the norm via $dN-d\mu$ gives \eqref{eq:R16}.

\section{Comparison over a range of radii}\label{global}

A tilde denotes convolution in $r$ with $e^{-|v|/10}/20$. Extend $\Delta$ by three below $\log(\max_l a_l)+200\ell$ and keep the true $\Lambda$. We prove for $R\ge(\max_l a_l)T^{1000}$ that
\[
 \widetilde\Lambda\le C\ell^2\widetilde\Delta+O(T^{-12}).
 \tag{R17}\label{eq:R17}
\]

We include the comparison because here the power varies with $T$ and the measures are supported on two types of segments.

\subsection{Frequency localization}
Write
\[
 \begin{gathered} f_0(y)=\1_{y\ge0}e^{-y}(1-e^{-y})^6,\quad \mathcal H=\langle S^{2\delta}|F''|^2\rangle/M,\\
 F(x)=\sum_i m_i f_0(x-z_i),\quad G(x)=\sum_i m_i f_0(z_i-x).\end{gathered}
\]

The continuous version of $S$ satisfies $S'=-D_-$ almost everywhere and $S(x+y)\le e^{|y|}S(x)$. Denote $P_{1/A},Q_{1/A}$ by $P^{[v]},Q^{[v]}$ for $A=e^v$ in the original coordinates. Let $\|Z_0\|^2=\langle |Z_0|^2\rangle$. For $|v|\le J$ fixed, introduce auxiliary masses $m_i'=m_i S(z_i)^\delta$ solely for the Fourier calculation. Then
\[
\begin{aligned}
 \|P^{[v]}(m')-S^\delta P^{[v]}\|&\le C_J\delta \sqrt Z,\\
 \|S^\delta(P^{[v]}-A P)\|&\le C_J\sqrt Z,
\end{aligned} \tag{R18}\label{eq:R18}
\]
and similarly on the right. At $v=0$, integrate the derivative in $S(z_i)^\delta-S(x)^\delta$ and interchange the sum and integral. The error is a one-sided exponential convolution of $\delta S^{\delta-1}D_-P$, dominated in absolute value by the convolution of $\delta S^\delta|D_-|$. To change radius use the kernel preceding \eqref{eq:R8}, now signed when $A<1$, with total mass $A$. From $S'=-D_-$,
\[
\begin{aligned}
 \|S(x)^\delta(S(x+y)-S(x))\|&\le |y|e^{\delta|y|}\sqrt Z,\\
 \|S(x)^\delta D_-(x+y)\|&\le e^{\delta|y|}\sqrt Z,\\
 \|(S(x+y)^\delta-S(x)^\delta)S(x+y)\|
 &\le C\delta (1+|y|)|y|e^{\delta|y|}\sqrt Z .
\end{aligned}
\]

For the last inequality bound the power difference by $\delta\max(S(x),S(x+y))^\delta|\log(S(x)/S(x+y))|$ and use $|\log u|\le C(1+|y|)|u-1|$ for $e^{-|y|}\le u\le e^{|y|}$. The first two bounds applied to $2P=S+D_-$ and the last applied to the weight in the convolution prove \eqref{eq:R18} since eventually $\delta<e^{-J}/4$.

With $D_-^{[v]}=P^{[v]}-Q^{[v]}$ we also have
\[
 \|D_-^{[v]}(m')\|\le A^{-\delta}\sqrt{A Z(r+v)}
                      +C_J\delta\sqrt Z .
 \tag{R19}\label{eq:R19}
\]

Where $S^{[v]}\ge AS$ the weight comparison is direct. Otherwise use $u(1-u^\delta)\le\delta(1-u)$ for $u=S^{[v]}/(AS)$ and add the two versions of the second bound in \eqref{eq:R18}. The factor $A$ under the radical comes from change of variables.

Fix $J\ge\log7$. The seven exponentials in $f_0$ and \eqref{eq:R18} give $\|F''(m')\|^2\le2M\mathcal H+C_J\delta^2 Z$. The Fourier multiplier for $D_-^{[v]}$ has modulus $2|\xi|/(A^{-2}+\xi^2)$. On $|\xi|\le e^{-J}$ the original multiplier is at most $2e^{-2J}$ times the one with $A=e^J$. On $|\xi|\ge e^J$ it is at most twice the one with $A=e^{-J}$. The intermediate frequencies are controlled by $C_J|\xi|^2|\widehat f_0(\xi)|$ since $\widehat f_0(\xi)=6!/\prod_{j=1}^7(j+i\xi)$. Apply Plancherel to the auxiliary masses, then \eqref{eq:R18}, \eqref{eq:R19} and \eqref{eq:R8}, to obtain
\[
 \Lambda(r)\le C_J\mathcal H(r)+C_J\delta^2\Lambda(r)
       +C e^{-J}(\Lambda(r-J)+\Lambda(r+J)).
\]

In fact the low-frequency squared factor after normalization is at most $CA^{-4}A^{1-2\delta} M(r+J)/M(r)\le CA^{-2}$ for $A=e^J$, and the high-frequency one is at most $Ce^{-J}e^{2\delta J}$. Translation after convolution costs only $e^{J/10}$. Choose $J$ large and then $T$ large to get $\widetilde\Lambda\le C\widetilde{\mathcal H}$.

\subsection{Curvature}
Let $B_-(x)$ be the supremum of $|F'|+|F''|+|F'''|$ on $[x-1,x]$ and $B_+(x)$ its counterpart for $G$ on $[x,x+1]$. Put
\[
 w_-=\frac{|FF''-(F')^2|}{P^2},\quad
 w_+=\frac{|GG''-(G')^2|}{Q^2},\quad
 e=\max_{1\le j\le7}|P_j/P-Q_j/Q|.
\]

We have $B_-\le CP$ and $B_+\le CQ$. In \eqref{eq:R18} take $A=1/j$, expand in exponentials and cancel the constant-field terms to get
\[
 \|S^\delta(F-P/7)\|^2+
 \sum_{j=1}^4(\|S^\delta F^{(j)}\|^2+\|S^\delta G^{(j)}\|^2)\le C Z.
\]

Indeed $\int f_0=1/7$ and each derivative through order four has integral zero. For a partition into intervals $I$ of length $a_0\le1$, use subscripts $I$ for suprema. The one-dimensional Sobolev inequality on intervals enlarged by two on each side, bounded variation of $S$ by a fixed factor there and overlap at most $C/a_0$ give
\[
 \E\sum_I S_I^{2\delta}[(B_I^-)^2+(B_I^+)^2]\le C Z/a_0 .
 \tag{R20}\label{eq:R20}
\]

Fix $0<\alpha_0<1/100$. Let $U_F=F''-(F')^2/F$ with value zero when $F=0$. Integrating $(F^{2\delta-1}(F')^3)'$ gives
\[
 \int F^{2\delta}U_F^2=\int F^{2\delta}(F'')^2+
 (1+4\delta)\int_{F>0}F^{2\delta-2}(F')^4/3 .
\]

The boundary term is $O(t^{9+12\delta})$ at distance $t$ to the right of the first source and decays exponentially at infinity. Kernel differentiation and H\"older give $|F^{(j)}|\le C F^{1-j/6}P^{j/6}$ for $1\le j\le3$. On $F<2\alpha_0 S$ the integral of $S^p$ is at most $CZ$ by the weighted bound for $F-S/14$, and $|F''|+|U_F|\le C F^{2/3}P^{1/3}$. On the complement $S^{2\delta}\le2F^{2\delta}$ for large $T$ and the ratio of $F^{2\delta}U_F^2$ to $P^pw_-^2$ is $(P/F)^{2-2\delta}$ when nonzero. Thus
\[
 \mathcal H\le C\alpha_0^{4/3}\Lambda+
 C\alpha_0^{-2}\langle P^p w_-^2\1_{F\ge2\alpha_0P>0}\rangle/M .
 \tag{R21}\label{eq:R21}
\]

In the range of \eqref{eq:R14} the first bound in \eqref{eq:R13} with the reconstructed $(B_-/P)^2$ divided by a constant, and its right counterpart, give by \eqref{eq:R20}
\[
 \int [(B_-/P)^2+(B_+/Q)^2]\,d\Gamma
 \le C(\Delta+\Lambda). \tag{R22}\label{eq:R22}
\]

Indeed at ordinary positions $F/P,w_-,B_-/P$ change by $O(\sqrt\zeta)$ under reconstruction, as do the reflected quantities. All source distances on one side shift by the same small amount, the first four kernel derivatives vanish at zero and are bounded by $Ce^{-y}$ for $y>0$. The bound persists under the unit-window supremum. Exceptional segments were estimated in Section~\ref{tests}.

\subsection{Two observations on the same line}
Let $h^0=h$ on active segments, zero elsewhere, so $ch^0\le\gamma\le Ch^0$. Choose $a_0$ small and then $\omega,\theta>0$ small. Write
\[
 m_0=\theta a_0/\ell,\quad A_0=\omega a_0,\quad
 V(x)=\int_{x-m_0}^x h^0,\qquad W(x)=\int_{x-a_0}^{x-m_0}h^0 .
\]

For $F(x)\ge\alpha_0P(x)>0$, $0<x-y=v\le a_0$ and positive $\gamma PQ$ at both points,
\[
 w_-(x)\le C_{\alpha_0}\left(
 \frac{e(x)+e(y)}v+
 v\left[\frac{B_-(x)}{P(x)}+\frac{B_+(y)}{Q(y)}\right]\right).
 \tag{R23}\label{eq:R23}
\]

If either angular error exceeds a small fixed number, use boundedness of $w_-$. Otherwise $F$ is comparable to $P(x)$ on $[y,x]$. Since $P(y)\le e^vP(x)$, the small discrepancy at $y$ implies $G(y)\ge c_{\alpha_0}Q(y)$, hence $G$ stays comparable to $Q(y)$ there. Put $L_-=F'/F$, $L_+=-G'/G$. The exponential expansions give $L_--L_+=O_{\alpha_0}(e)$ and $L_-'+L_+'=O_{\alpha_0}(e)$ at both ends. The difference quotient of $L_--L_+$ differs from its derivative at $x$ by at most $C_{\alpha_0}v[B_-(x)/P(x)+B_+(y)/Q(y)]$. Use the derivative sum and $w_-=(F/P)^2|L_-'|$ to get \eqref{eq:R23}.

On $\mathcal A=\{F\ge\alpha_0P>0,\ V\le2(A_0+W)\}$ we claim
\[
 \Gamma(w_-^2\1_{\mathcal A})\le C_{\alpha_0}
 \left[m_0^{-2}(\textstyle\sum_{j=1}^7\Delta(r-\log j)+T^{-40})
 +(a_0^2+\omega)(\Delta+\Lambda)\right].
 \tag{R24}\label{eq:R24}
\]

Here and below $\Gamma(f)=\int f\,d\Gamma$ and $\Gamma(E)$ denotes the measure of a set. Divide $w_-$ into dyadic levels $[\tau,2\tau)$. Within a level in $\mathcal A$ with $\gamma PQ>0$ call a point good if
\[
 e/m_0+a_0(B_-/P+B_+/Q)<c_{\alpha_0}\tau .
\]
The remaining points are covered by \eqref{eq:R15} and \eqref{eq:R22}. For $c_{\alpha_0}$ small, \eqref{eq:R23} forces
$e(y)/m_0+a_0 B_+(y)/Q(y)\ge 2c_{\alpha_0}\tau$ at every $y\in[x-a_0,x-m_0]$ with $\gamma PQ>0$ preceding a good point $x$.

Work configuration by configuration in a partition interval of length $a_0$. The good points of one level are less than $m_0$ apart. Let $x_*$ be their supremum when nonempty. Their $h^0$ integral is at most $V(x_*)\le2(A_0+W(x_*))$ by continuity of sliding integrals. Throughout the earlier window $P(y)\ge F(y)\ge c_{\alpha_0}P(x)$ and $Q(y)\ge e^{-a_0}Q(x)$. Thus $h^0(y)>0$ there suffices for $\gamma PQ>0$. Also $P,Q$ are separately comparable among all good points of the interval, across levels. For $s<t$ good, $c_{\alpha_0}P(t)\le F(s)\le P(s)\le e^{a_0}P(t)$ and $c_{\alpha_0}Q(s)\le G(t)\le Q(t)\le e^{a_0}Q(s)$, using the lower bound for $G(s)/Q(s)$.

Multiply the $W(x_*)$ term by $\tau^2\sup_{\rm good}(PQ)^q$ at this level. The result is bounded by a constant times the integral of $\tau^2\gamma(PQ)^q$ in the earlier window. To see this even for an unattained supremum, approach it through good points and apply the preceding inequalities at each interior $y$. Window endpoints have measure zero. A fixed $y$ is used by at most two partition intervals per level. The sum of eligible $\tau^2$ is at most $C_{\alpha_0}(e(y)/m_0+a_0B_+(y)/Q(y))^2$ by geometric summation. For the $A_0$ term take the highest nonempty good level in the interval. There $\tau P\le C B_-$ and $\tau Q\le C B_+$ since $|w_--w_+|\le Ce$. Summing lower levels costs at most $C_{\alpha_0}A_0 S_I^{2\delta}B_I^-B_I^+$ before normalization, hence $C_{\alpha_0}\omega\Lambda$ in total by \eqref{eq:R20}. This proves \eqref{eq:R24}.

Reconstruct $V,W$ from the left. The omitted length on this side is at most $2\zeta$. Even for a missing segment far to the left, the order of the remaining ones is unchanged, so the omitted portion and the two window boundaries cost at most $CB\zeta$. Test the second bound of \eqref{eq:R13} with the reconstructed version of
\[
 w_-^2\1_{\{F\ge(3\alpha_0/2)P>0\}}\1_{\{V\le(3/2)(A_0+W)\}}
\]
divided by a constant. The margins in the two thresholds allow \eqref{eq:R24} plus $C\Delta$ to control the part of \eqref{eq:R21} with $V\le A_0+W$.

On $[j,j+a_0]$ put $J_j(x)=A_0+\int_j^x h^0$. Outside the first $m_0$ units, $V>A_0+W$ implies $J_j(x)>2J_j(x-m_0)$. The nonnegative difference of logarithms integrates to at most $m_0\log(1+B/\omega)$. Hence the exceptional length is at most $m_0(1+\log(1+B/\omega)/\log2)$. With $Pw_-\le CB_-$ and \eqref{eq:R20} the normalized cost is at most $C_\omega\theta\Lambda$. In \eqref{eq:R21} choose $\alpha_0$ small first, then $a_0,\omega$ and finally $\theta$. For any fixed $\eta>0$ we obtain
\[
 \mathcal H\le\eta\Lambda+C_\eta\ell^2(\textstyle\sum_{j=1}^7\Delta(r-\log j)+T^{-40}).
\]

At arbitrary radii $\mathcal H\le C\Lambda\le C$ by the derivative estimate above. At the centers of \eqref{eq:R17}, the convolution mass below $7(\max_l a_l)T^{200}$ is $O(T^{-79})$. Convolve, apply the frequency comparison and absorb for small $\eta$. This proves \eqref{eq:R17}.

\section{A local estimate at high rates}\label{local}

\subsection{Two adjacent radii}
In the range of \eqref{eq:R14} put
\[
 \begin{gathered}
 w_d=\frac hB\1_{\{h\ge dH_*,\ \text{not short}\}},\qquad
 w=w_1,\qquad J=\int w\,dN,\quad G=\int w\,d\Gamma,\\
 E_0=T^{-30}+(H_*/B)\Lambda,\qquad
 D_r=\Delta(r-\log2)+\Delta(r)+\Delta(r+\log2).
 \end{gathered}
\]

Here $G$ is a scalar. By \eqref{eq:R16}, $\int |w_d-w|(dN+d\Gamma)\le C_d E_0$ for every fixed $d>0$.

Use $A=P_2/P$, $A'=Q_2/Q$, $D=P_{1/2}/P$ and $D'=Q_{1/2}/Q$, reserving $D$ in this section for this ratio. Fix $\eta=10^{-3}$ and $b_0=\eta/4$. On $PQ>0$ let
\[
 \mathcal B_0=\{|A-A'|>\eta\}\cup\{D/D'\notin[3/4,4/3]\}.
\]

In \eqref{eq:R14} with $j=2$ the integrand on the first event is at least $\eta^{2q}/4$. With $j=1/2$ it is at least $(4/3+3/4-2)/4$ on the second, since $D,D'\ge1$. Thus
\[
 \Gamma(\mathcal B_0)\le CD_r+O(T^{-35}). \tag{R25}\label{eq:R25}
\]

Put $J_{\rm v}=\langle w(P^p\1_{\{A\le6\eta\}}+Q^p\1_{\{A'\le6\eta\}})\rangle/(2M)$. We need
\[
 \begin{aligned}
 G&\le C(J+E_0),\\
 \int w\1_{\{A\le\eta\ \text{ or }\ A'\le\eta\}}\,d\Gamma
 &\le C(J_{\rm v}+D_r+E_0).
 \end{aligned}\tag{R26}\label{eq:R26}
\]

Test \eqref{eq:R9} at first attainment of the rate $u\in[H_*,B]$. Below $u/2$ the norm coefficient is at most $Ce^{-c\sqrt u}$ as in \eqref{eq:R16}, and elsewhere at most two. Integrate against $du/B$ plus mass $H_*/B$ at $H_*$. The product weight is $w$ since $\gamma=0$ on short segments. Apart from short segments and $O(T^{-40})$, the norm weight is at most $Cw_{1/2}$, which can be replaced by $Cw$ at cost $CE_0$. Use the basic readings for the first line. For the second, remove \eqref{eq:R25}, so both target ratios are at most $2\eta$. On each side require the reconstructed ratio to be at most $3\eta$. At ordinary positions this covers the target and implies that the true ratio on that side is at most $6\eta$. Exceptional segments cost only the integral error from Section~\ref{tests}.

\subsection{Moving a one-sided test}
Write $v=y-x>0$ and, for $P(x)>0$, let $R_{xy}=e^{-v}P(x)/P(y)$ be the share of $P(y)$ already present at $x$. Use
\[
 \begin{aligned}
 I_1&=[10,11],&L_1&=1,&L_1^+&=1,\\
 I_2&=[1,2],&L_2&=\1_{\{A\le6\eta\}},&
 L_2^+&=\1_{\{A\le7\eta\}}.
 \end{aligned}
\]

Define for $i=1,2$
\[
 \begin{aligned}
 \Omega_i&=\{(x,y):y-x\in I_i,\ P(x)>0,\ R_{xy}\ge1-b_0,\ L_i^+(x)=1\},\\
 V_i(y)&=\int w(x)\1_{\Omega_i}(x,y)\,dx,\qquad
 J_i^-=\langle wP^p L_i\rangle/M.
 \end{aligned}
\]

Define $V_i^+,J_i^+$ by exchanging sides and reversing orientation. Then $J_1^-+J_1^+=2J$ and $J_2^-+J_2^+=2J_{\rm v}$. We claim
\[
 J_i^-\le C\bigg(\Delta+T^{-30}+\frac G{H_*}+\int V_i\,d\Gamma\bigg).
 \tag{R27}\label{eq:R27}
\]

Shrink each window by $1/4$ at both ends, raise the share threshold to $1-b_0/2$ and use $L_i$ at the starting point. Denote the resulting reading by $V_i^{\mathrm in}$. If $Q(x)\le c_0P(x)$ where $c_0=b_0e^{-22}/4$, then
\[
 e^{-v}P(x)\le P(y)\le e^{-v}P(x)+e^v Q(x),\qquad
 R_{xy}\ge(1+c_0e^{2v})^{-1}\ge1-b_0/2 .
\]

Integrating $P(y)^p$ over the inner window gives at least $\tfrac12 e^{-11p}P(x)^p$. Otherwise $P^p\le c_0^{-q}(PQ)^q$ and $w>0$ implies $\gamma\ge cH_*$. Tonelli gives
\[
 J_i^-\le C\big(\langle P^p V_i^{\mathrm in}\rangle/M+G/H_*\big).
 \tag{R28}\label{eq:R28}
\]

On the reconstructed side take the observation endpoint as origin. Each complete segment has known family, physical distance and clock, so $w$ is known there and is set to zero off the segments. Compute $\check V_i$ by trimming $1/8$ off each end, using share threshold $1-3b_0/4$ and second starting threshold $6.5\eta$. No position inside the true segment or information on a crossing gap is used.

At ordinary positions the total deleted length $d_*$ is at most $2\sqrt\zeta$. Match retained segments isometrically in order. At corresponding interior positions $x,\hat x$ the earlier sources agree, their distances change by at most $d_*$ and $w$ is unchanged. The separation $y-x$ changes by at most $d_*$. Hence nonzero $A$ and $R_{xy}$ change by factors between $e^{-3d_*}$ and $e^{3d_*}$. Empty source sets stay empty. By the strict margins the eligible inner positions remain eligible after deletion and eligible reconstructed positions map back to the outer set. The missing integral is at most $d_*$. Therefore
\[
 V_i^{\mathrm in}(y)-2\sqrt\zeta\ \le\ \check V_i(y)
       \ \le\ V_i(y)+2\sqrt\zeta .
 \tag{R29}\label{eq:R29}
\]

For the reverse reading the possible long omission is covered by the exceptional-segment estimate. Apply \eqref{eq:R29} to the $P^p$ integral, then \eqref{eq:R13} to $\check V_i$, then \eqref{eq:R29} to the $d\Gamma$ integral. Since $0\le\check V_i\le1$, exceptional and exterior costs are $O(B\sqrt\zeta+\Delta)$. Together with \eqref{eq:R28} this proves \eqref{eq:R27} and its reflection.

\subsection{The short move forces a discrepancy}
Restrict throughout to $(x,y)\in\Omega_i$, $w(x)>0$ and $\gamma(y)P(y)Q(y)>0$. Then $\gamma(x)P(x)Q(x)>0$. Write $T_{xy}=e^{-v}Q(y)/Q(x)$. Off the sources,
\[
 0<T_{xy}\le1,\qquad
 \frac{P(y)Q(y)}{P(x)Q(x)}=\frac{T_{xy}}{R_{xy}}\le (1-b_0)^{-1}.
 \tag{R30}\label{eq:R30}
\]

The final inequality uses the share restriction in $\Omega_i$.

For $i=2$, if $x\notin\mathcal B_0$, then $A'(x)\le8\eta$. The mass in $(x,y)$ retains at least a fraction $e^{-v}$ of its contribution to $Q(x)$ in $Q_2(x)$. Consequently $1-T_{xy}\le e^v A'(x)\le8\eta e^2$. Keeping the distant sources in $P_{1/2}(y)$ and $Q_{1/2}(x)$ gives
\[
 D(y)\ge e^{v/2}R_{xy}D(x),\qquad
 D'(y)\le e^{-v/2}D'(x)/T_{xy}.
\]

If $y$ were also outside $\mathcal B_0$ we would have the contradiction
\[
 \frac{16}{9}\ \ge\
 \frac{D(y)/D'(y)}{D(x)/D'(x)}
 \ \ge\ e^v R_{xy}T_{xy}
 \ \ge\ e(1-b_0)(1-8\eta e^2)>2.55 ,
 \tag{R31}\label{eq:R31}
\]

Thus at least one end lies in $\mathcal B_0$.

Write $\nu(x)=\gamma(x)(P(x)Q(x))^q/M$. On the specified set, \eqref{eq:R30}, $w(x)\le C\gamma(x)/B$ and $\gamma(y)\le CB$ imply
\[
 w(x)\nu(y)\le C\nu(x).
\]

For $y$ in the bad set use $V_2(y)\le1$. For other pairs change the weight first and then integrate over $y$,
\[
 \begin{aligned}
 \int V_2\,d\Gamma
 &\le \Gamma(\mathcal B_0)+C\,\E
       \int_{x\in\mathcal B_0}\nu(x)
          \int_{y-x\in I_2}dy\,dx\\
 &\le (1+C)\Gamma(\mathcal B_0).
 \end{aligned}
\]

The normalization $M$ is global and identical at both points. The reverse test obeys the same bound, so \eqref{eq:R25} and \eqref{eq:R27} give
\[
 J_{\rm v}\le C(D_r+T^{-30}+G/H_*). \tag{R32}\label{eq:R32}
\]

\subsection{The long move and absorption}
On $\Omega_1$, $A(y)\le e^{-v}R_{xy}A(x)+1-R_{xy}\le e^{-10}+b_0<\eta$. Fix $\theta>0$ small. Where $\gamma(y)\le\theta\gamma(x)$, \eqref{eq:R30} gives $w(x)\nu(y)\le C\theta w(x)\nu(x)$, costing at most $C\theta G$ since the window has length one. Else $y$ is active and $h(y)\ge c\theta h(x)$, so $w(x)\le C_\theta w_{c\theta}(y)$. Integrating over $x$, apply \eqref{eq:R16} in the strip $c\theta H_*\le h<H_*$ and the second bound in \eqref{eq:R26} elsewhere. This costs at most $C_\theta(J_{\rm v}+D_r+E_0)$.

By \eqref{eq:R27}, \eqref{eq:R32} and their reflections, $J\le C\theta G+C_\theta(D_r+E_0+G/H_*)$. Use the first bound in \eqref{eq:R26}, choosing $\theta$ so the first term costs at most $J/4$ plus a multiple of $E_0$, then $T$ so the last costs at most the same. Thus
\[
 J+G\le C(D_r+E_0),\qquad
 \widetilde{J+G}\le C\widetilde\Delta+O(T^{-12}).
 \tag{R33}\label{eq:R33}
\]

For the second inequality take the centers of \eqref{eq:R17}. Fixed translations cost a constant and $(H_*/B)\widetilde\Lambda\le C(\ell^8/B)\widetilde\Delta+O(T^{-12})$. The small-radius tail has mass $O(T^{-79})$ with integrand bounded by $CB$ (using the field definitions there). Restoring short segments also costs at most $O(T^{-12})$.

\section{Propagation at a fixed radius}\label{prop}

\subsection{Deviation from unit rate}
For $2\le u\le H$ apply \eqref{eq:R9} in each family at age $u$ and add. Below $u$ the norm coefficient is at most $Ce^{-(u-\max(v,1))}$. For $v\ge u$ and $h\le H_*$, \eqref{eq:R11} gives $\gamma\ge(1-C\ell^{-100})h$ and $k\le1+C\ell^{-100}$ on nonshort segments. For higher rates use \eqref{eq:R16} and $h\le C\gamma$, treating short segments separately. Thus
\[
 \int_{v\ge u}(h-1)d\mu
 \le C(\ell^{-100}+\Lambda)+C\int_{v<u}e^{-(u-\max(v,1))}dN .
\]

The left side is the entire positive deviation. Averaging over $u\in[2,H]$ makes the last term $O(1/H)$. Conversely, $\gamma\le h+k-1$, $k\ge1$ and $dN\ge d\mu$ imply $\int h\,d\mu\ge1-\Delta$. Since $\int d\mu\le1$,
\[
 \int|h-1|\,d\mu\le C(\Delta+\Lambda+\ell^{-90}). \tag{R34}\label{eq:R34}
\]

For each family the exact identity is
\[
 \int_l h\,d\mu-\int_l dN+\Delta_l
 =\int_l(h+k-1-\gamma)d\mu+\int_l(k-1)(dN-d\mu)+T^{-40}.
\]

Put $E_1(t)=\ell^{-1}t^{-2b}+\ell^{500}(t^{-2(1+b)/3}+t^{-1-b}+t^{-3b})$. By \eqref{eq:R34} the additional cost in the first term at low rates is at most
\[
 C\ell^{40}t^{-2b}\sqrt{\Delta+\Lambda+\ell^{-90}}
 \le C\ell^{-8}(\Delta+\Lambda)+C\ell^{88}t^{-4b}+C\ell^{-5}t^{-2b}.
\]

The last two terms fit $CE_1(t)$. The second integral at low rates costs $C\alpha H_*\Lambda$. At high rates the two integrals, excluding short segments, cost at most a constant times $\alpha\int_{h>H_*}h^2d\mu+\alpha\int_{h>H_*}h\,dN$ there, hence $C\alpha B(G+J)$ by \eqref{eq:R11}. We have proved
\[
 \int_l h\,d\mu\le\int_l dN-\Delta_l+
 C\ell^{-8}(\Delta+\Lambda)+C\ell^{-1/4}(J+G)+CE_1(t_l).
 \tag{R35}\label{eq:R35}
\]

Here $G,J$ are as in Section~\ref{local} and $\sum_l(\int_l dN-\Delta_l)=1-\Delta$.

\subsection{The increment for powers slightly above two}
The derivative of the left integral under infinitesimal shortening at a point $x$ of a gap, per unit scaled length removed, is
\[
 I^-=-P(x)^p+pP(x)\int_0^\infty e^{-y}P(x+y)^{p-1}dy.
\]

The first term deletes length. The other differentiates the contribution of the sources on the left at positions to the right. Denoting the integral by $J_P$, we have $P'=-P$ and $J_P'=J_P-P^{p-1}$ between sources, so $I^-$ is constant there. Define $I^+$ by reflection and $I=(I^-+I^+)/2$. Both terms are nonnegative since $P(x+y)\ge e^{-y}P(x)$ and similarly on the right. If either side is empty, $I=0$. H\"older gives $\langle I\rangle\le(p-1)M$.

For $\varepsilon=p-2$ and $z\ge0$,
\[
 0\le z^{1+\varepsilon}-1-(1+\varepsilon)(z-1)
 \le \varepsilon(z-1)^2 ,
\]

For $\varepsilon>0$ use $(1+t(z-1))^{\varepsilon-1}\le(1-t)^{\varepsilon-1}$ in the integral remainder. Expanding about $P(x)$ and using $\int_0^\infty e^{-y}P(x+y)dy=(P+Q)/2$, the affine part of $I^-$ is
\[
 (p-1)[(1-p/2)P^p+(p/2)P^{p-1}Q]\le(p-1)(PQ)^q
\]
by the tangent to $z^q$ at one. Its average with the reflected expression differs from $(p-1)(P^p+Q^p)/2$ by at most $C S^{p-2}(P-Q)^2$, by scaling to $S=1$ and expanding about the midpoint. The left remainder is bounded by
$C\varepsilon S^{2\delta}\int_0^\infty e^{-y}|P(x+y)-P(x)|^2dy$.
The translation estimates used in \eqref{eq:R18} bound its integral by $C\varepsilon Z$, and similarly on the right. At low rates we can multiply by $h$ since $\varepsilon H_*\le2\ell^{-24}$.

For the high rates write $U_y=P(x+y)-e^{-y}P(x)$. On $PQ>0$ integrate the increment due to $U_y$, using $\int e^{-y}U_y\,dy=Q/2$, to get
\[
 I^-=\frac{p(p-1)}2(PQ)^q\mathbb E_x A^\varepsilon,\quad
 A=\frac{e^{-y}P+s'U_y}{\sqrt{PQ}},\quad
 d\mathbb P_x=\frac{2e^{-y}U_y}{Q}dy\,ds',\quad 0\le s'\le1 .
\]

As $U_y\le e^y Q$, $|\log A|\le\log2+y+|\log(P/Q)|/2$. We have $\Gamma(|\log(P/Q)|>v)\le CB e^{-qv}$. Changing order of integration gives $\E_x e^{y/2}=4Q_{1/2}/(3Q)$ and
\[
 \int \frac{Q_{1/2}}{Q}d\Gamma
 \le\frac{CB}{M}\langle P^q Q^{q-1}Q_{1/2}\rangle\le CB,
\]
by H\"older with reciprocal exponents $q/p,(q-1)/p,1/p$ and \eqref{eq:R8}, omitting the middle factor when $q=1$. Thus the joint tail of $|\log A|$ under $d\Gamma\,d\PP_x$ is bounded by $CB e^{-cv}$. Beyond $C_7\ell$ its integral even with $A^\varepsilon$ is $O(T^{-35})$ for a large fixed $C_7$. Elsewhere $\tfrac p2 A^\varepsilon\le1+C\varepsilon\ell$. Use \eqref{eq:R16} for the high-rate error and $I\le C Z_m^p$ on short segments. We conclude
\[
 \begin{aligned}
 \left|\langle I\rangle_l/M-(p-1)\int_l dN\right|&\le C\Lambda,\\
 \langle h I\rangle_l/M
 &\le(p-1)\int_l h\,d\mu+C\ell^{-8}\Lambda+O(T^{-25}).
 \end{aligned}\tag{R36}\label{eq:R36}
\]

In particular $I=PQ$ at $p=2$.

\subsection{Two clocks}
For a single family take $t_1=s,a_1=1$. For a pair use this rule on the new family and set $t_2=s+\lambda(s-s_0)$, $a_2=c_*e^{\lambda(s-s_0)}\le1$ on the old one, with $0\le\lambda\le\ell^{-10}$. The relative shortening speeds are $h$ and $h+\lambda(h-1)$, respectively. Thus
\[
 \partial_s\mathcal F=\langle hI\rangle/M
                    +\lambda\langle(h-1)I\rangle_2/M,
\]
with zero second term for one family. Apply \eqref{eq:R36} and the sum of \eqref{eq:R35} to the first term. For the additional term use \eqref{eq:R35} for family two alone and subtract the lower bound in \eqref{eq:R36}, leaving $-\lambda(p-1)\Delta_2$ plus errors. Hence at large radii
\[
 \partial_s\mathcal F\le(p-1)(1-\Delta)
   +C\ell^{-8}(\Delta+\Lambda)+C\ell^{-1/4}(J+G)
   +C\sum_l E_1(t_l)+O(T^{-25}).
\]

There are finitely many configurations and thinning outcomes, and the absolute derivative at all radii is bounded by $CB$. Convolve at $r_0$ with tail error $O(BT^{-79})$. By \eqref{eq:R17} and \eqref{eq:R33} the positive coefficient of $\widetilde\Delta$ is $O(\ell^{-6}+\ell^{-1/4})$, absorbed by the negative term. The clocks have speed at least one, and
\[
 1+\int_{T/2}^{2T} E_1(t)dt=O(U/\ell).
\]

Indeed the last three power terms gain factors $T^{-(2-4b)/3},T^{-(1-b)},T^{-b}$ relative to $U$ before logarithms. Removing the convolution at both ends costs $O(1)$ by \eqref{eq:R8}. Thus on any such time interval
\[
 \mathcal F(s_b,r_0)\le\mathcal F(s_a,r_0)
            +(p-1)(s_b-s_a)+O(U/\ell). \tag{R37}\label{eq:R37}
\]

\section{Changing the sample}\label{switch}

\subsection{Deterministic cells}
For $X=e^{x(s)}$ we have
\[
 C(s-\tau(\log D))\ge\min(1,D/X). \tag{R38}\label{eq:R38}
\]

For $X^{1/2}\le D\le X$ integrate $h\tau'\le CB T^{-b}<1$ between the logarithms. For smaller $D$, $Y(s-\tau(\log D))\le Bs=o(\log X)$. For $D\ge X$ the left side is one.

Suppose the unscaled distance between successive masses contains at least the right side of \eqref{eq:R38}. Use deterministic physical cells of length $\lfloor X\rfloor$ or $\lceil X\rceil$ with a possibly shorter final cell. For a fixed pattern number just the occupied cells. Two points whose cell numbers differ by at least two have physical separation at least $\lfloor X\rfloor$, so summing the truncated ratios along the path gives at least $1/2$. Taking one intermediate point every two occupied cells gives a lower bound $\lfloor k/2\rfloor/2$ at index difference $k$.

Let $M_j$ be the two-sided mean energy of the sources in cell $j$ alone with their relative positions preserved, integrated on the whole line. The internal fields directed outwards at its two ends are bounded by $(2pM_j)^{1/p}$ using the tails. The incoming left field $B_j$ at the first point satisfies
\[
 B_j\le C\sum_{i<j}e^{-c(j-i)/R_0}M_i^{1/p}.
\]

Write a jump in \eqref{eq:R7} as $p\int_0^{m_i}(P(z_i-)+u)^{p-1}du$. Separating the internal and external terms gives a cost bounded by $CM_j$ plus
\[
 C B_j^{p-1}\sum_{i\in j}m_i e^{-(p-1)(z_i-z_{{\rm first},j})}
 \le C B_j^{p-1}M_j^{1/p},
\]
since $p-1\ge1$. Apply H\"older over cells and the convolution bound with kernel sum $O(R_0)$. Reflecting gives
\[
 M_{\rm config}\le C R_0^{p-1}\sum_j M_j . \tag{R39}\label{eq:R39}
\]

Empty cells may now be restored before integration over configurations.

Put $m_0=\lceil e^{x(T/2)}\rceil$, $T_m=\tau(\log m_0)=T/2+o(1)$, and $E_p(n)=\log A_p(n)-(p-1)\tau(\log n)$. On the original line the single-cell energy is at most the count to the power $p$. Apply $A_p(m_0)$ in each deterministic cell, padding by zeros. At $s=T/2$ we get
\[
 M(s,r_0)\le R_0^{p-1}D_1 e^{(p-1)s+\mathcal E},
 \qquad \mathcal E=E_p(m_0)^++O(1). \tag{R40}\label{eq:R40}
\]

We keep this form with a nonnegative error budget $\mathcal E$. Each application of \eqref{eq:R37} adds $O(U/\ell)$.

\subsection{A conditional moment comparison}
Thin an old family with cumulative probability $\pi_o$ independently at rate $\pi_n/\pi_o$. At the start of the mixed evolution take $t_1=t_2=s$, $a_1=1$, $a_2=e^{-L_0}$. Compare with the old family alone at the later time $s+d$, where
\[
 d=H+2+L_0/B,\qquad C(v+d)\le e^{-L_0}C(v)\quad(v\ge0).
\]

Indeed at least $L_0/B$ units of the interval lie at the capped rate. We claim
\[
 M_{\rm mix}(s,r_0)
 \le C R_0^{p-1}\big[M_{\rm old}(s+d,r_0)+\pi_n^{1-p}D_1\big].
 \tag{R41}\label{eq:R41}
\]

Fix the original configuration and all labels producing the old family. Its positions at $s+d$ are now fixed. In a deterministic cell of length $\lfloor e^{x(s)}\rfloor$ each old gap between two new points has nonnegative age at $s$. Thus the mixed distance between them is at least their distance on the delayed old line. By \eqref{eq:R7} the mixed single-cell energy is bounded above by that of the new masses placed on the delayed old line.

For independent fresh Bernoulli labels $\xi_i$ and the unit left kernel $f_i(x)$ from old point $i$ of this cell at a fixed position $x$ on the delayed line, put $Z_i=\xi_i f_i(x)/\pi_n$. Then
\[
 \sum_i\mathbb E_{\xi}Z_i=\sum_i f_i(x)/\pi_o,\qquad
 \sum_i\mathbb E_{\xi} Z_i^p=\frac{\pi_n}{\pi_o}\pi_n^{-p}\sum_i f_i(x)^p .
\]

For independent nonnegative $Z_i$, $V=\sum_i Z_i$, $2\le p\le3$, separating $Z_i$ from $V-Z_i$ gives
$\E V^p\le2\sum_i\E Z_i^p+2\E V(\E V^p)^{(p-1)/p}$.
Hence $\E V^p\le C[(\E V)^p+\sum_i\E Z_i^p]$.

Integrate over $x$ and add the reflection. Since $\int f_i^p=1/p$, the diagonal terms over all cells after full expectation cost at most
\[
 C\,\frac{\pi_n}{\pi_o}\pi_n^{-p}\E K_o
 = C\,\frac{\pi_n}{\pi_o}\pi_n^{-p}\pi_o D_1
 = C\pi_n^{1-p}D_1.
\]

Here $K_o$ is the old count. The mean-field terms sum to at most a constant times the full old energy by positivity. The new gaps in the mixed line ensure \eqref{eq:R38}, so \eqref{eq:R39} and these bounds prove \eqref{eq:R41}. No conditioning on the cells hit by the new sample was used. In particular the second application leaves no factor $\pi_o^{-1}$.

If $\pi_n^{-1}\le e^s$, substitution of \eqref{eq:R40} at $s+d$ costs at most $(p-1)d+O(\ell)$ in the error at $s$, including the extra factor $R_0^{p-1}$. Only the comparison uses the later time.

\lead{Deleting old lengths and collecting the final mass}
If the total scaled old length is at most one, removing it multiplies each incoming contribution by at most $e$. The integral form of \eqref{eq:R7} shows that the energy increases by at most a factor $e^{p-1}$. In all cases the post-deletion energy is at most $Z_m^p/p$ by collapsing all gaps. Conversely if the full scaled span is at most one the tail after the last mass gives a lower bound $e^{-p}Z_m^p/(2p)$.

\section{Two rounds of thinning}\label{rounds}

\subsection{Removing the original gaps}
Choose $C_2>2$ large, then $C_4>C_2+10$ and finally $C_5$ large. Set
\[
 x_-=x(T-C_4T/B),\qquad m_-=\lceil e^{x_-}\rceil,\qquad
 J_0=C_5T/\ell,\qquad L_*=H+2+2J_0/B .
\]

Let $M_c$ be the number of deterministic cells of length $m_-$ hit by the original points. Put $\mathcal D=\{K>e^{C_2T}\}\cup\{M_c>e^{J_0}\}$. Uniformly for $2\le p\le2+2\epsilon$,
\[
 \E[K^p;\mathcal D]\le2e^{-20T}D_1 . \tag{R42}\label{eq:R42}
\]

For the first event use $K^p\le K^4e^{-(4-p)C_2T}$ there and \eqref{eq:R2}. For the second split the hit indicators by parity of cell index. Each subsequence has at least a whole cell between successive members, hence a bound $\kappa_c=\rho_0(m_-)$ on all cuts. Its length $n_c$ is at most $2+N/m_-$, and
\[
 \kappa_c\le CT^{-b},\qquad \kappa_c\log(2+n_c)\le C T/B .
\]

In the power case $\tau'\asymp T^{-b}$ on $[x_-,L]$. In the constant case $\kappa/g(\kappa)=O(1)$. Use \eqref{eq:R3} with $p_0=\lfloor c_b\ell\rfloor$ for a small fixed $c_b>0$ such that $4^{p_0}\le T^{b/2}$. Then $\xi=o(1)$ and, including the parity split,
\[
 \E M_c^{p_0}
 \le D_1\exp\{C p_0\log(2+p_0)+C p_0 4^{p_0}T/B\}
 =D_1 e^{o(T)} .
\]

Markov gives $\PP(M_c>e^{J_0})\le e^{-(c_b C_5+o(1))T}D_1$. Apply H\"older with exponents $4/p,4/(4-p)$ and \eqref{eq:R2}, taking $C_5$ large since $p\le5/2$. This proves \eqref{eq:R42}.

The left endpoints of original gaps of length at least $m_-$ lie in distinct cells. At old time $T+L_*$ and coefficient at most one, the total unscaled original length on $\mathcal D^c$ is at most
\[
 e^{J_0}e^{-2J_0}+e^{C_2T}e^{-C_4T}=o(1).
 \tag{R43}\label{eq:R43}
\]

For the second term use $D<m_-\Rightarrow\log D<x_-$. This bound used only the preliminary moments.

\subsection{The schedule}
Take
\[
 \begin{aligned}
 W_1&=\ell^{500}J_0/B,& W_2&=\ell^{500}W_1/B,\\
 s_0&=T-4W_1,&s_1&=T-4W_2,\\
 \pi_1&=e^{-T+5W_1},&\pi_2&=e^{-T+5W_2},\\
 L_1&=4W_2+L_*,&L_2&=H+2+20W_1/B,\\
 d_i&=H+2+L_i/B\quad(i=1,2),&
 f_i&=H+2+20W_i/B\quad(i=1,2).
 \end{aligned}\tag{R44}\label{eq:R44}
\]

Thus $L_2=f_1$. Let $K_i$ denote the sampled counts at cumulative probabilities $\pi_i$. The second thinning has conditional probability $\pi_2/\pi_1$. Use $\lambda_1=L_1/(s_1-s_0)$ and $\lambda_2=L_2/(T-s_1)$. Direct substitution gives
\[
 \begin{aligned}
 J_0/B&=C_5 T^{1-b}\ell^{-3/4},&
 J_0/B^2&=C_5 U/\sqrt\ell,\\
 W_1&=C_5 T^{1-b}\ell^{499+1/4},&
 W_2&=C_5 U\ell^{999+1/2}.
 \end{aligned}
\]

In particular $W_1=o(T)$, $W_2=o(J_0/B)$, $\lambda_i=O(\ell^{-500})$ and all clocks stay in $[T/2,2T]$. At entry $\pi_1^{-1}\le e^{s_0}$ and $\pi_2^{-1}\le e^{s_1}$. We shall use
\[
 \begin{gathered}
 J_0/B=o(\epsilon W_1),\quad W_1/B=o(\epsilon W_2),\\
 d_1=O(U/\sqrt\ell),\qquad
 d_2+f_2+\ell=o(U/\sqrt\ell),\qquad f_1=O(W_1/B).
 \end{gathered}\tag{R45}\label{eq:R45}
\]

All these statements are for fixed $0<b<1/2$.

If at fixed $p$ we obtain $E_p(N)^+\le E_p(m_0)^++C F(T)$ with $F(T)=T^\sigma\ell^\nu$, $\sigma>0$, then $F(T_m)/F(T)\to2^{-\sigma}<1$ and iteration gives $E_p(N)^+\le C'F(T)$. On shorter lengths $\epsilon$ increases, $p$ stays fixed and the constant-clock restriction is preserved. Bounded times are covered by \eqref{eq:R2}. Each iteration below is completed at all lengths before the next estimate is used.

\subsection{First iteration and the first change of sample}
Propagate the original family from $T/2$ to $T+L_*$ by \eqref{eq:R37} and \eqref{eq:R40}. Apply the terminal lower bound on $\mathcal D^c$ by \eqref{eq:R43} and add \eqref{eq:R42}. This yields $E_p(N)^+\le E_p(m_0)^++O(J_0/B)$ since $H+\ell+U/\ell=o(J_0/B)$. Thus
\[
 E_p(N)^+\le C J_0/B,\qquad 2\le p\le2+2\epsilon .
 \tag{R46}\label{eq:R46}
\]

For $p\le2+\epsilon$ use the moment at $2+2\epsilon$ and \eqref{eq:R45} to get
\[
 \E[K^p;K>e^{T+W_1}]
 \le D_1 e^{(p-1)T-\epsilon W_1/2}. \tag{R47}\label{eq:R47}
\]

Now evolve the original family to $s_0+d_1$ and use \eqref{eq:R41} to start the mixed line at $s_0$. Until $s_1$ the new clock is $s$, the old clock is $s+\lambda_1(s-s_0)$ and the old coefficient is $\exp(-L_1+\lambda_1(s-s_0))$. At $s_1$ the old clock equals $s_1+L_1=T+L_*$ and its coefficient equals one. Remove the original gaps using \eqref{eq:R43}. On the remaining event the post-deletion energy is bounded in expectation by
\[
 \E[(K_1/\pi_1)^p;\mathcal D]
 \le\pi_1^{-p}\E[K^p;\mathcal D]
 \le 2e^{(p-20)T}D_1 .
\]

This fits \eqref{eq:R40} already at $s_1$. A tail estimate at $T$ alone would miss a factor $e^{4(p-1)W_2}$. We have \eqref{eq:R40} at $s_1$ for the pure first sample on the original measure, with
\[
 \mathcal E\le E_p(m_0)^++O(d_1+\ell+U/\ell).
 \tag{R48}\label{eq:R48}
\]

No subsequent cut is tested conditionally on $\mathcal D^c$.

\subsection{Second iteration before the second thinning}
Given $1\le K\le e^{T+W_i}$ the marginal count $K_i$ has law $\mathrm{Bin}(K,\pi_i)$ with $\pi_i K\le e^{6W_i}$. For $j=\lceil e^{10W_i}\rceil$ the binomial bound $(e\pi_iK/j)^j$ is at most $e^{-50T}$ since $W_i/\log T\to\infty$. Also $(K_i/\pi_i)^p\le e^{8T}$ there. Jensen followed by subtraction of this tail gives
\[
 \E[(K_i/\pi_i)^p;\ K_i\le e^{10W_i}\mid K]\ge K^p/2.
 \tag{R49}\label{eq:R49}
\]

The zero case is immediate.

For $p\le2+\epsilon$ continue the first sample alone from \eqref{eq:R48} to $T+f_1$. When $K_1\le e^{10W_1}$ its length is at most $e^{-10W_1}$. Use the terminal lower bound and \eqref{eq:R49} with $i=1$, then add \eqref{eq:R47}. Since $d_1+f_1+\ell+U/\ell=O(W_1/B)$, iteration gives
\[
 E_p(N)^+\le E_p(m_0)^++O(W_1/B),\qquad
 E_p(N)^+\le C W_1/B \quad(2\le p\le2+\epsilon).
 \tag{R50}\label{eq:R50}
\]

Use this at $2+\epsilon$ for $p\le2+\epsilon/2$ to deduce
\[
 \begin{aligned}
 \E[K^p;K>e^{T+W_2}]
 &\le D_1\exp\{(p-1)T+C W_1/B-\epsilon W_2/2\}\\
 &\le D_1\exp\{(p-1)T-\epsilon W_2/3\}.
 \end{aligned}\tag{R51}\label{eq:R51}
\]

In particular the tail needed to remove the first sample has been proved without the second sample or the target estimate.

\subsection{The second change and the final iteration}
Return to \eqref{eq:R48} at $s_1$. The continuation used to prove \eqref{eq:R50} is not part of this path. Propagate the pure first sample to $s_1+d_2$. Apply \eqref{eq:R41} at $s_1$ and use old clock $s+\lambda_2(s-s_1)$ with coefficient $\exp(-L_2+\lambda_2(s-s_1))$ and new clock $s$. At $T$ the first sample has clock $T+L_2$ and coefficient one. Remove its gaps as follows.

\begin{enumerate}
\item If $K>e^{T+W_2}$, bound the post-deletion energy by $(K_2/\pi_2)^p$. Given $K$ its expectation is at most $C(K^p+\pi_2^{1-p}K)$ by the independent sum bound. Use \eqref{eq:R51} and $\pi_2^{1-p}D_1\le e^{(p-1)T}D_1$.
\item If $1\le K\le e^{T+W_2}$ and $K_1>e^{10W_1}$, the first-sample tail conditional on $K$ costs at most $e^{-50T}$ since $W_2\le W_1$. The deterministic bound $(K_2/\pi_2)^p\le e^{8T}$ gives a total at most $e^{-42T}D_1$. This uses no independence between the two counts.
\item Otherwise the first-sample length is at most $e^{10W_1}e^{-20W_1}$, so the deletion bound applies.
\end{enumerate}
We have \eqref{eq:R40} at $T$ for the pure second sample. Continue to $T+f_2$. Its length on $K_2\le e^{10W_2}$ is at most $e^{-10W_2}$. Use the terminal lower bound, \eqref{eq:R49} for $i=2$ and \eqref{eq:R51} to recover the full count moment.

The five lengths of propagation are
\[
 (s_0+d_1-T/2),\quad (s_1-s_0),\quad d_2,\quad
 (T-s_1),\quad f_2 .
\]

They sum to $T/2+d_1+d_2+f_2$. Each delay in \eqref{eq:R41} is counted once. The total cost of the entries, terminal comparison, propagation errors and the logarithm of the radius is at most
\[
 C\left(H+\ell+U/\ell+J_0/B^2+W_1/B^2+W_2/B\right)
 =O(U/\sqrt\ell).
\]

Thus $E_p(N)^+\le E_p(m_0)^++O(U/\sqrt\ell)$. Iterating proves the first assertion of \eqref{eq:R1}.

\section{General amplitudes and the upper expansions}\label{upper}
Write $K_j=\#\{i:2^j\le Y_i<2^{j+1}\}$ and $e_j=2^{2j}\E K_j$, so $\sum_j e_j\le D_2$. By Cauchy--Schwarz and the count bound,
\[
 2^{j+k}\E K_j K_k\le e^{T+O(U/\sqrt\ell)}\sqrt{e_je_k}.
\]

For $j\ge k$, H\"older with $K_j^{4/3}\le K_j^4$ and \eqref{eq:R2} gives
\[
 2^{j+k}\E K_jK_k
 \le C e^{CT}2^{-(j-k)/2} e_j^{3/4}e_k^{1/4}.
\]

At each fixed difference the sums of the products of powers of $e_j,e_k$ in both bounds are at most $\sum e_j$. Use the second bound for differences above $C'(1+T)$ with $C'$ large. The rest cost a factor $O(1+T)$ in the first bound. Since $\sum_iY_i\le2\sum_j2^j K_j$, monotone convergence and $O(\ell)=o(U/\sqrt\ell)$ prove Proposition~\ref{mainup}. A fixed starting distance for the power constraint can be handled by splitting into residue classes and retaining physical indices. The nearest possible nonzero indices on opposite sides are then separated by at least the modulus as well as by the original distance.

The expansion of $\log\Gamma(1+z)$ for Euler's gamma function and duplication give
$\log(\mathcal B(z)/(\pi z))=-2z\log2+\pi^2z^2/24+O(z^3)$. Inverting,
\[
 g(x)=x/\pi+2\log2\,(x/\pi)^2+
          (6\log^2 2-\pi^2/24)(x/\pi)^3+O(x^4).
\]

In the power case $U\asymp L^{1-3\beta}$ and the integrated fourth-order remainder is $O(1+\log L+L^{1-4\beta})$. Consequently
\[
\begin{aligned}
 \log\Gamma(N)\le{}&
  \frac{a}{\pi(1-\beta)} L^{1-\beta}
 +\frac{2\log 2\,a^2}{\pi^2(1-2\beta)} L^{1-2\beta}\\
 &+\frac{(6\log^2 2-\pi^2/24)a^3}{\pi^3(1-3\beta)} L^{1-3\beta}
     +O\left(\frac{L^{1-3\beta}}{\sqrt{\log L}}\right).
\end{aligned} \tag{R52}\label{eq:R52}
\]

For constant cuts, summing consecutive blocks first and then bounding the diagonal block terms gives $\Gamma_\kappa(mn)\le\Gamma_\kappa(m)\Gamma_\kappa(n)$. Padding to $m^{\lceil\log_m N\rceil}$ shows the limit exists and equals $\inf_{m\ge2}\log\Gamma_\kappa(m)/\log m$. For each small $\kappa$ choose an integer $N$ with $T=g(\kappa)\log N\sim g(\kappa)^{-1/b}$. We may use $C_0=2$. Then
\[
 \lambda(\kappa)\le g(\kappa)+C\,g(\kappa)T^{-2b}/\sqrt{\log T}
 \le g(\kappa)+C'\kappa^3/\sqrt{\log(1/\kappa)}.
 \tag{R53}\label{eq:R53}
\]

\section{Matching lower bounds}\label{lower}

\subsection{Constant cuts}
Set $z=g(\kappa)<1/2$, $D=\lfloor N/C_6\rfloor$ for large fixed $C_6$ and $U_0(x)=(2x)^{-z}$. Give each integer starting point intensity one. Jump $j$ steps with probability $p_j=U_0(j-1/2)-U_0(j+1/2)$ for $1\le j\le D$ and stop with probability $p_*=U_0(D+1/2)$. Take $p_j=0$ for $j>D$. Restrict the sum of the translated cluster laws to clusters hitting $[1,N]$ and record their points there. This measure has mass at most $N/p_*$.

At an adjacent cut, offsets $i,j$ from the two ends give crossing weight $p_{i+1+j}$ and left marginal continuation weight $S(i)=U_0(\min(i,D)+1/2)$. For $w(j)=(j+1/2)^{(z-1)/2}$ and $X=i+1/2$,
\[
 \sum_{j\ge0} p_{i+1+j}w(j)
 \le\int_0^\infty (-U_0'(X+v))v^{(z-1)/2}dv
 =\mathcal B(z)U_0(X)w(i)\le\kappa S(i)w(i).
\]

On $[j,j+1]$ both factors decrease and the power is convex. The integral is a beta integral. A fixed left history contributes the same product of observed step weights to both sides of the row bound, since the continuation beyond the first right point has mass one. Reversing the gaps gives the column bound. The Schur test proves the adjacent constraint. Window readings extend to full histories with zero contribution from clusters missing the window. More distant cuts follow by ignoring coordinates.

The geometric count satisfies $\E K^2\ge p_*^{-2}$ and $\E K^3\le6p_*^{-3}$. Since $\sum j p_j\le\sum_{i<D} S(i)\le C Dp_*$, a gap given the count has mean at most $CDp_*$ for fixed $z$ and sufficiently large $D$. The span $J'$ thus satisfies $\E[K^2 J']\le CDp_*^{-2}$. Taking $C_6$ large and counting starts in the first half of the window with span at most $N/2$ gives numerator at least $cNp_*^{-2}$ and denominator $N/p_*$. Therefore $\Gamma_\kappa(N)\ge c_\kappa N^z$. Together with \eqref{eq:R53} this proves Theorem~\ref{constant}. The length limit precedes $\kappa\downarrow0$.

\subsection{The logarithmic lower bound}

For a nonconstant constraint, paths may renew inside the unobserved interval. We use one result on this point from the companion paper. We state the precise input and carry out the finite-window calculation here.

\lead{Renewal input \cite[Lemma 2.1]{endpoint}}
Let $\alpha$ be continuous, positive, nonincreasing and constant on $(-\infty,0]$, with $\alpha(s-z)\le(1+z/s_0)^{C_1}\alpha(s)$ for $z\ge0$. For fixed $C_1$ take $s_0$ sufficiently large and $\sup\alpha$ sufficiently small. Let $d_j=j+1/2$ and, for integer $D\ge2$, set
\[
 U(x)=\exp\left(-\int_{-\log2}^{\log x}\alpha(s)\,ds\right),\quad
 S(j)=U(d_{\min(j,D)}),\quad p=S(D),\quad p_l=S(l-1)-S(l).
\]
Start an unsigned unit cluster with intensity one at each integer. After each point stop with probability $p$ and jump $l\ge1$ with unconditional probability $p_l$. One may force a stop at any deterministic count cap. For the sum of these translated laws, the uncentered norm between the nonempty fragments at $(-\infty,0]$ and $[k,\infty)$, for tests zero on empty fragments, is at most
\[
 \mathcal B(q)+4q e^{-1/(3q)},\qquad q=\alpha(\log(k-1/2)).
 \tag{R54}\label{eq:R54}
\]
This bound, including the paths with intermediate renewals, is the only input from \cite{endpoint}.

\lead{Choice of profile}
Take $\kappa(s)=a[\log(e+e^s)]^{-\beta}$ on $s\ge0$. Solve
\[
 \mathcal B(\alpha(s))(1+2e^{-1/(3\alpha(s))})=\kappa(s+s_0)
\]
on the small increasing branch and extend $\alpha$ constantly to the left. The derivative of the left side tends to $\pi$ at zero, so $|(\log\alpha)'|\le C_1/(1+s+s_0)$ with a fixed $C_1$ before increasing $s_0$. Integration, including across zero, proves the comparison required in the renewal input. As $\mathcal B(q)\ge2q$ for small $q$ and $s_0+\max(0,\log(k-1/2))\ge\log k$, \eqref{eq:R54} is at most $\kappa(\log k)$.

Choose $D=\lfloor N/50\rfloor$. The inverse used here differs from $g(x)$ by $O(xe^{-1/(2x)})$ at small input $x$, by the mean value theorem and $\alpha\sim x/\pi$. This error is integrable along $\kappa$. The fixed shift and changing the upper integration endpoint from $\log d_D$ to $L$ cost $O(1)$. The difference $\kappa(s)-as^{-\beta}=O(e^{-s}s^{-\beta-1})$ at infinity also costs $O(1)$ because $g'$ is bounded near zero. Hence
\[
 -\log p=\tau(L)+O(1)
 =\frac a\pi I_\beta(L)+2\log2\,(a/\pi)^2 I_{2\beta}(L)
       +c_3a^3 I_{3\beta}(L)+O(1+I_{4\beta}(L)).
 \tag{R55}\label{eq:R55}
\]

\lead{Truncation and normalization}
Force a stop at $\lceil p^{-2}\rceil$ points. Write $K,J'$ for count and span. The geometric tail gives $pK$ converging to a mean-one exponential law, $\E(pK)^3\le6$ and hence $\E(pK)^2\to2$. Summation by parts gives
\[
 \frac{\sum_{l=1}^D l p_l}{D p}
     =\frac1D\sum_{j=0}^{D-1}\left(\frac{U(d_j)}{U(d_D)}-1\right)=o(1).
\]
Indeed the ratios converge uniformly to one on $j\ge\varepsilon D$ for each fixed $\varepsilon>0$ since $\alpha(s)\to0$. The earlier contribution is $O(\sqrt\varepsilon)$ using $(d_D/d_j)^{1/2}$ as a majorant. Given $K$, the mean of each gap is therefore $o(Dp)/(1-p)$, so $\E K^2 J'=o(Dp^{-2})$. In particular $\E[K^2\1_{\{J'\le N/2\}}]\ge3p^{-2}/4$ for large $N$.

Restrict to clusters hitting $[1,N]$. Every window test extends to the corresponding half-line and vanishes when its visible portion of the window is empty. The diagonal integral is $N\E K\le N/p$ by counting all translates of each point. For $J'\le N/2$ at least $N/2$ integer starts place the whole cluster in the window. The integral of the squared sum is therefore at least $3N/(8p^2)$. Dividing the finite measure by its total mass leaves the ratio unchanged and yields a binary law. Thus
\[
 \Gamma(N)\ge 3/(8p),\qquad \log\Gamma(N)\ge\tau(L)-O(1). \tag{R56}\label{eq:R56}
\]
Together with \eqref{eq:R52} and \eqref{eq:R55} this proves Theorem~\ref{power}. The gain over the cubic scale uses $b<1/2$ in \eqref{eq:R37} and \eqref{eq:R45}. It gives no conclusion at $\beta=1/3$.

\section*{Statement on AI use}
OpenAI tools, including Codex, assisted with the development and review of the estimates, the organization of the proofs and the preparation of the English text and LaTeX source. In particular this assistance concerned the one-sided tests, the change of sample and the renewal comparison. No formal verification is claimed for these results.

\end{document}